\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,longtable}
\usepackage[margin=2.5cm]{geometry}
\usepackage{hyperref}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\OO}{\mathrm{O}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\GL}{\mathrm{GL}}

\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{remark}{Remark}
\newtheorem{observation}{Observation}
\newtheorem{question}{Question}
\theoremstyle{definition}
\newtheorem{definition}{Definition}
\newtheorem{example}{Example}
\newtheorem{algorithm}{Algorithm}

\title[{Classic enumeration of genera}]{The classic enumeration of genera
of even definite lattices}
\author{Mathieu Dutour Sikiri\'c}
\address{Mathieu Dutour Sikiri\'c, MSM-programming, Karlovacka Cesta 28B, 10452 Klinca Selo, Croatia}
\email{mathieu.dutour@gmail.com}
\date{November 2026}

\begin{document}
\begin{abstract}
We revisit the enumeration of a genus of even positive definite lattices
by Kneser neighbours, certified by the mass. We work at primes dividing
the determinant, where the projective spaces are smallest, schedule the
exploration of the neighbour graph by a random walk and by orders based
on a Hecke bookkeeping, and compute canonical forms through the Weyl
chamber of the root system. Genera of rank up to $19$ with up to
$40\,617$ classes are enumerated in minutes.
\end{abstract}
\maketitle

\section{Introduction}

A genus of positive definite lattices is a finite set of isometry
classes, and listing its classes is a basic task of the computational
theory of quadratic forms: the classes of a genus are the input of the
computation of spaces of modular forms (theta series, algebraic modular
forms), of classifications of lattices with prescribed properties, and
of the many tables built on them. The standard method is Kneser's
\cite{Kneser}: starting from one lattice of the genus, build its
$p$-neighbours, which are again in the genus, recognise the classes they
belong to, and continue from the new classes. Schulze-Pillot
\cite{SchulzePillot} and Scharlau--Hemkemeier \cite{ScharlauHemkemeier}
made it a practical algorithm, and Voight \cite{VoightKneser} gives a
modern account. The process stops when the classes found account for the
whole mass of the genus, $\sum 1/|\Aut(L)|$, which is known in advance by
the Smith--Minkowski--Siegel mass formula; this is what certifies the
result.

The method is implemented in Magma \cite{Magma}, and among open source
systems in Hecke.jl \cite{Hecke} and SageMath \cite{Sage};
Section~\ref{sec:comparison} compares the program described here with the
latter two.

The cost of the method has three parts: the orbits of the automorphism
group of a class on the lines of $L/pL$, one canonical form (or one
series of isometry tests) per orbit to recognise the neighbour, and the
automorphism group of each new class. Two features dominate. First, the
number of lines is $(p^n - 1)/(p - 1)$, so the prime $p$ must be as small
as possible; in rank $19$ it is $5.2 \cdot 10^5$ at $p = 2$ and $1.9 \cdot
10^{15}$ at $p = 7$. Second, almost all of the work is wasted: in a
systematic expansion more than $90\%$ of the neighbours built are classes
already known, and about half of the classes are expanded completely
before the mass closes. The classic setting of the theory assumes that
$p$ does not divide the determinant, which for the genera of even
determinant excludes $p = 2$ and makes most of them out of reach.

This note describes what was done to make the enumeration practical on
genera of rank $14$ to $19$ with tens of thousands of classes. There are
four parts.
\begin{enumerate}
\item \emph{Primes dividing the determinant}
(Section~\ref{sec:neighbours}). Kneser's construction, restricted to the
vectors $v$ with $b(v, L) \not\subseteq p\ZZ$, stays in the genus at
every prime. We count the lines that give neighbours, show that the
neighbour relation is symmetric, and explain why the more general notion
of neighbour can leave the genus when $p$ divides the determinant.
\item \emph{Scheduling the exploration} (Sections~\ref{sec:hecke}
and~\ref{sec:schedule}). The neighbour graph is not known in advance, and
the task is to find a set of edges reaching every vertex at the least
cost. We combine a random walk, which harvests most classes cheaply, with
full expansions chosen by a Hecke bookkeeping that tells, for every
class, how many of its neighbours are still unexplained.
\item \emph{Canonical forms and automorphism groups}
(Section~\ref{sec:canonical}). The lattices met have large root systems.
Fixing a Weyl chamber removes the Weyl group from the problem, and the
canonical form, the automorphism group and the isometry test are then
computed on a small configuration.
\item \emph{The orbits on the projective space} (Section~\ref{sec:orbits}),
which at $p = 2$ can be computed on bitmasks.
\end{enumerate}
The test data, the measurements and the final runtimes are gathered in
Section~\ref{sec:results}, which also reports the ideas that did not
work. All the algorithms described here are
implemented in the program \texttt{GENUS\_Enumerate} of
\texttt{polyhedral\_common} \cite{polyhedral_common}, together with the
canonical forms and automorphism groups of
Section~\ref{sec:canonical}.

\section{Genera and neighbours}\label{sec:neighbours}

\subsection{Genera}
A lattice is a free $\ZZ$-module $L$ of rank $n$ with a symmetric bilinear
form $b : L \times L \to \ZZ$; it is positive definite if $b(x, x) > 0$
for $x \ne 0$, and even if $b(x, x) \in 2\ZZ$ for all $x$. With a basis
$e_1, \dots, e_n$ it is given by its Gram matrix $A = (b(e_i, e_j))$, up
to $A \mapsto P A P^T$ with $P \in \GL_n(\ZZ)$, and its determinant $d =
\det A$ does not depend on the basis. Two lattices are isometric, or in
the same class, if there is a bijective linear map between them preserving
$b$.

\begin{definition}
Two lattices $L$ and $L'$ are in the same \emph{genus} if $L \otimes \RR
\cong L' \otimes \RR$ and $L \otimes \ZZ_q \cong L' \otimes \ZZ_q$ for
every prime $q$, the isometries being of the extended forms over $\RR$ and
over the $q$-adic integers $\ZZ_q$.
\end{definition}

Isometric lattices are in the same genus, and a genus is a finite union of
classes \cite{OMeara}. The rank, the signature, the parity and the
determinant are invariants of the genus, but they do not determine it:
the genus is a local invariant at every prime, and the determinant only
records the product of the local determinants.

\begin{example}
$A_3 \oplus A_3$ and $A_1 \oplus A_1 \oplus D_4$ are both even, positive
definite, of rank $6$ and determinant $16$, but their discriminant groups
$L^\# / L$ are $(\ZZ/4)^2$ and $(\ZZ/2)^4$, so they are not in the same
genus: $L \otimes \ZZ_2$ is not the same.
\end{example}

The \emph{level} of an even lattice is the smallest positive integer $N$
such that $N A^{-1}$ is the Gram matrix of an even lattice; it is also an
invariant of the genus, and DefLatDB records it in its labels. For even
lattices, Nikulin \cite{Nikulin} shows that the genus is
determined by the rank, the signature and the discriminant form, the
finite group $L^\# / L$ with the quadratic form $x \mapsto b(x, x) \bmod
2\ZZ$. Concretely, a genus is described by the Jordan decompositions of
$L \otimes \ZZ_p$ at the primes $p \mid 2d$,
\[
L \otimes \ZZ_p = U_0 \perp p\, U_1 \perp p^2\, U_2 \perp \cdots,
\]
with $U_k$ unimodular, the component of scale $p^k$. Conway and Sloane
\cite{ConwaySloane} encode it in a symbol, which we use for the genera of
the test data. For example $II_{19,0}\, 2^{1}_{7}\, 9^{-1}\, 5^{1}$, or in
the notation of DefLatDB $\{1\}^{-18}_{II}\{2\}^{1}_{7}\{9\}^{-1}\{5\}^{1}$,
is the genus of the even positive definite lattices of rank $19$ and
determinant $90$ whose $2$-adic decomposition is an even unimodular
component of rank $18$ and sign $-$ plus a $2$-modular component of rank
$1$ and oddity $7$, with one component of scale $9$ at $3$ and one of
scale $5$ at $5$.

\subsection{Deciding the genus}
The definition quantifies over all primes, but only finitely many
matter, and each local condition is a finite computation. For a lattice
$L$ with Gram matrix $A$ of determinant $d$:
\begin{enumerate}
\item \emph{Primes not dividing $2d$.} For $q \nmid 2d$, $L \otimes \ZZ_q$
is unimodular, and a unimodular $\ZZ_q$-lattice is determined by its rank
and the square class of its determinant. So two lattices of the same rank
and determinant are isometric at every such $q$, and the real condition
is the signature.
\item \emph{Jordan decomposition at $p \mid 2d$.} Let $k = v_p(d) + 1$, and
$k = v_2(d) + 3$ at $p = 2$. Work in $\ZZ/p^k\ZZ$, which determines $L
\otimes \ZZ_p$. Repeatedly take an entry of $A$ of minimal $p$-adic
valuation. If it can be taken on the diagonal, it splits off a block
$(a)$: clear its row and column by symmetric elimination, which only
divides by a unit. For $p$ odd this is always possible, since if $v(a_{ij})
< \min(v(a_{ii}), v(a_{jj}))$, replacing $e_i$ by $e_i + e_j$ gives a
diagonal entry $a_{ii} + 2a_{ij} + a_{jj}$ of valuation $v(a_{ij})$. At $p =
2$ the minimum may be attained only off the diagonal; then the $2 \times 2$ block
$\left(\begin{smallmatrix} a_{ii} & a_{ij} \\ a_{ij} & a_{jj}
\end{smallmatrix}\right)$, whose determinant is $a_{ij}^2$ times a unit,
splits off. The result is a block diagonal form whose blocks, grouped by
their scale $p^j$, are the Jordan components $p^j U_j$.
\item \emph{Odd $p$.} Record for every scale $p^j$ the rank $n_j$ of $U_j$
and the Legendre symbol $\varepsilon_j = \left(\frac{\det U_j}{p}\right)$.
Two lattices are isometric over $\ZZ_p$ if and only if these data agree
\cite[Theorem 92:2]{OMeara}, \cite[Ch.~15, \S 7]{ConwaySloane}.
\item \emph{$p = 2$.} Record for every scale $2^j$ the rank $n_j$, the sign
$\varepsilon_j = +$ if $\det U_j \equiv \pm 1 \bmod 8$ and $-$ otherwise,
the type (II if $U_j$ is even, I if it has an odd diagonal entry), and,
for type I, the oddity, the trace of a diagonalisation of $U_j$ modulo
$8$. Unlike the odd case, these data depend on the decomposition: the
oddities are only defined up to their sums over compartments, maximal
runs of consecutive type I components, and signs can walk between
components linked by a train. Conway and Sloane put the symbol in a
canonical form by these two rules, and two lattices are isometric over
$\ZZ_2$ if and only if their canonical $2$-adic symbols are equal
\cite[Ch.~15, \S 7.3--7.6]{ConwaySloane}.
\end{enumerate}
Two lattices are in the same genus exactly when they have the same rank,
signature and determinant and the same local symbols at the primes
dividing $2d$. For even lattices the discriminant form gives an equivalent
test \cite{Nikulin}. The cost is a few eliminations on $n \times n$
matrices modulo small prime powers, negligible next to an enumeration. In
the program the genus of a neighbour is never tested
(Section~\ref{sec:leave}), but this is the test one would use, and
Proposition~\ref{prop:npoints} below reads the number of neighbour lines
off the same decomposition.

The \emph{mass} of the genus $G$ is
\[
m(G) = \sum_{[M] \in G} \frac{1}{|\Aut(M)|},
\]
where $\Aut(M) = \OO(M)$ is the finite group of isometries of $M$. It is
given by the Smith--Minkowski--Siegel mass formula as a product of local
factors, without knowing the classes \cite{ConwaySloaneMass}. An
enumeration has found all classes exactly when the masses of the classes
found add up to $m(G)$.

\subsection{Kneser neighbours}
Let $L$ be even of rank $n$, with Gram matrix $A$, and let $p$ be a prime.
The construction is Kneser's \cite{Kneser}; we follow the presentation of
Scharlau--Hemkemeier \cite[\S 2]{ScharlauHemkemeier} and Voight
\cite[\S 3]{VoightKneser}, who assume $p \nmid d$, and add the condition
(a) below, which is automatic in that case and essential otherwise. A
point of $\PP^{n-1}(\FF_p)$, the line of a vector $v \in L$ modulo $pL$, is
\emph{admissible} if
\[
\text{(a) } b(v, L) \not\subseteq p\ZZ, \qquad
\text{(b) } b(v, v) \in p \ZZ \text{ for } p \text{ odd},\ b(v, v) \in 4\ZZ
\text{ for } p = 2.
\]
Both conditions depend only on the line: (a) is $Av \not\equiv 0 \pmod
p$, and (b) says that $v$ is isotropic modulo $p$ (that $b(v, v)/2$ is
even, at $p = 2$). This is what the program tests on each point.

\begin{lemma}\label{lem:lift}
An admissible line has a representative $v$ with $b(v, v) \in p^2\ZZ$
($b(v, v) \in 8\ZZ$ at $p = 2$), and for any such representative the
lattice
\[
N = L_v + \ZZ\, \frac{v}{p}, \qquad L_v = \{ x \in L : b(x, v) \in p\ZZ\},
\]
is even, integral, and depends only on the line. Different lines give
different lattices $N$.
\end{lemma}

\begin{proof}
By (a) there is $e$ in the basis with $b(v, e) \not\equiv 0 \bmod p$. For
$v' = v + p a e$, $b(v', v') = b(v, v) + 2pa\, b(v, e) + p^2 a^2 b(e, e)$.
For $p$ odd, $b(v, v) = p c$ and $c + 2a\, b(v, e) \equiv 0 \bmod p$ has a
solution $a$. For $p = 2$, $b(v, v) = 4c$, $b(e, e)$ is even, and
$b(v', v') \equiv 4(c + a\, b(v, e)) \bmod 8$, which vanishes for $a = c$.
Condition (a) gives $[L : L_v] = p$, and the corrected norm makes $N$
integral and even: $b(v/p, x) \in \ZZ$ for $x \in L_v$, and $b(v/p, v/p) \in
\ZZ$, in $2\ZZ$ at $p = 2$. Two corrected representatives of the same line
are $v$ and $v' = \mu v + p w$ with $\mu$ prime to $p$ and $w \in L$.
Multiplying $v$ by $\mu$ does not change $N$: $L_{\mu v} = L_v$, and
$L_v + \ZZ\, \mu v/p$ contains $v \in L_v$ and $\mu v/p$, hence $v/p$, since
$\mu$ and $p$ are coprime. So we may take $\mu = 1$; then the two norm
conditions force $b(v, w) \equiv 0 \bmod p$, that is $w \in L_v$, and $L_v +
\ZZ\, v'/p = L_v + \ZZ\, v/p$. Finally $N$
determines $L_v = L \cap N$ and the line of $v$, since $v/p$ generates $N
/ L_v$.
\end{proof}

We call $N$ the neighbour of the line. The program builds it exactly as in
the proof: it tests (a) and (b) on the line, then corrects the
representative.

In Kneser's general sense a $p$-neighbour of $L$ is an integral lattice
$\Pi$ on $L \otimes \QQ$ with $[L : L \cap \Pi] = [\Pi : L \cap \Pi] = p$.
Such a $\Pi$ has the determinant of $L$.

\subsection{Why primes dividing the determinant matter}
The literature on neighbours assumes $p \nmid d$ (\cite{Kneser},
\cite[\S 2]{ScharlauHemkemeier}, \cite[Definition 3.10]{VoightKneser}).
Then condition (a) holds for every primitive $v$, the two notions of
neighbour agree, the neighbours are in the genus because a unimodular
$\ZZ_p$-lattice is determined by its rank, its determinant and its type,
and for $n \ge 3$ the $p$-neighbour graph is connected on each spinor
genus, by strong approximation. But an even lattice of odd rank has even
determinant, and all the genera considered here have even $d$, so $p = 2$
always divides $d$. The smallest prime not dividing $d$ is $7$ for $d =
30$, with $1.9 \cdot 10^{15}$ lines in rank $19$, and $11$ for $d = 210$,
with $4.2 \cdot 10^{14}$ lines in rank $15$. Everything that makes these
genera tractable therefore happens at a prime dividing the determinant,
and the three properties have to be reconsidered there: whether the
neighbours stay in the genus, which lines give neighbours, and whether the
graph is connected.

\subsection{Do the neighbours leave the genus?}\label{sec:leave}
It is often said that $p$-neighbours for $p \mid d$ can leave the genus.
This is true for the general notion and false for the construction above,
and the difference is condition (a).

\begin{proposition}\label{prop:genus}
Let $p$ be any prime and $N$ the neighbour of an admissible line, built
from a representative $v$ as in Lemma~\ref{lem:lift}. Then $N$ is in the
genus of $L$. More precisely, $v$ and a vector $x \in L \otimes \ZZ_p$
with $b(x, v) = 1$ span a hyperbolic plane $H$ with $L \otimes \ZZ_p = H
\perp M$, and $N \otimes \ZZ_p = H' \perp M$ with $H' = \ZZ_p v/p + \ZZ_p\,
px \cong H$.
\end{proposition}

\begin{proof}
Let $v$ be the corrected representative, so that $b(v, v) \in p^2\ZZ$
($8\ZZ$ at $p = 2$). Evenness and the determinant follow from (a), the
corrected norm and $[L : L_v] = [N : L_v] = p$. For a prime $q \neq p$ the
indices are prime to $q$, so $N \otimes \ZZ_q = L \otimes \ZZ_q$; and $N
\otimes \RR = L \otimes \RR$. At $p$, write $L_p = L \otimes \ZZ_p$;
condition (a) gives $x \in L_p$ with $b(x, v) = 1$. The sublattice $H =
\ZZ_p v + \ZZ_p x$ has Gram matrix
\[
\begin{pmatrix} a & 1 \\ 1 & c \end{pmatrix}, \qquad a = b(v, v) \in p^2
\ZZ_p,\ c = b(x, x),
\]
of determinant $ac - 1 \in \ZZ_p^\times$. A unimodular sublattice splits
off: $L_p = H \perp M$ with $M = H^\perp$. Since $M \perp v$, $M \subseteq
(L_v)_p$, and for $h = \alpha v + \beta x \in H$ one has $b(h, v) = \alpha a
+ \beta \equiv \beta \bmod p$. Hence $(L_v)_p = (\ZZ_p v + \ZZ_p\, p x)
\perp M$ and
\[
N_p = H' \perp M, \qquad H' = \ZZ_p \frac{v}{p} + \ZZ_p\, p x, \qquad
\text{Gram} \begin{pmatrix} a/p^2 & 1 \\ 1 & p^2 c \end{pmatrix}.
\]
$H'$ is integral (and even for $p = 2$, since $a \in 8\ZZ_2$) and
unimodular of the same determinant $ac - 1$ as $H$. For $p$ odd a
unimodular $\ZZ_p$-lattice is determined by its rank and the square class
of its determinant, so $H' \cong H$. For $p = 2$, $H$ and $H'$ are even
unimodular binary $\ZZ_2$-lattices, isometric to the hyperbolic plane or
to the anisotropic plane, which are told apart by the square class of
the determinant ($-1$ against $3$); here both determinants are $\equiv -1
\bmod 16$, so $H \cong H'$ is the hyperbolic plane. In both cases $N_p
\cong H \perp M = L_p$.
\end{proof}

\begin{remark}
Schulze-Pillot \cite[property (v)]{SchulzePillot} proves the same for $p
\parallel d$, through Eichler's maximal lattices; there condition (a)
holds automatically for primitive $v$ with $p^2 \mid b(v, v)$. When $p^2
\mid d$ this fails: a primitive $v$ can satisfy $b(v, L) \subseteq p\ZZ$,
and $\ZZ v/p + L$ then has determinant $d / p^2$. The program rejects such
$v$: condition (a) is tested on every line.
\end{remark}

So the neighbour changes only the unimodular component of $L \otimes
\ZZ_p$; the components of scale $p, p^2, \dots$ are kept, and the other
primes are not affected. Conversely, a neighbour $\Pi$ in the general
sense either is the neighbour of an admissible line, or $\Pi = (L \cap \Pi) + \ZZ
v/p$ with $v \in L \cap pL^\# \setminus pL$, a vector that fails
condition (a). Such vectors exist only when $p \mid d$, since otherwise
$pL^\# = pL$. For them $L_v = L$, the intersection $L \cap \Pi$ is some
sublattice of index $p$ of $L$, and the argument above, which needs the
unimodular plane $H$, is not available: $\Pi$ has the determinant of $L$
but its components of scale $p^k$ can be redistributed, and it can lie in
another genus of the same determinant. The program never builds these
exceptional neighbours, so it never needs a genus test. The enumeration
is in any case self-checking: a lattice from another genus would add a
term $1/|\Aut|$ foreign to the genus, and the masses would not close.

\subsection{Which lines give neighbours}
Write $L \otimes \ZZ_p = U \perp M'$ with $U$ unimodular of rank $r$ and
$M'$ of scale divisible by $p$; at $p = 2$ write further $M' = W \perp
M''$ with $W$ the $2$-modular component and $M''$ of scale divisible by
$4$. Since $L$ is even, $U$ is even at $p = 2$, and $q(x) = b(x, x)/2$
induces a nondegenerate quadratic form $\bar q$ on $U / 2U$. On $W / 2W$,
$q$ modulo $2$ is a linear form $\lambda$, nonzero exactly when $W$ is
odd.

\begin{proposition}\label{prop:npoints}
The number $n_p(L)$ of admissible points of $\PP^{n-1}(\FF_p)$ depends only on $L \otimes \ZZ_p$, so it is a constant $n_p(G)$
of the genus.
\begin{enumerate}
\item For $p$ odd, $n_p(G) = Z_p(U) \, p^{n - r} / (p - 1)$, where
$Z_p(U)$ is the number of nonzero isotropic vectors of $U / pU$.
\item For $p = 2$, $n_2(G) = Z_2(U)\, 2^{n - r}$ if $W$ is even, with
$Z_2(U)$ the number of nonzero zeros of $\bar q$, and $n_2(G) = (2^r - 1)
\, 2^{n - r - 1}$ if $W$ is odd.
\end{enumerate}
In particular $n_p(G) = 0$ exactly when $r \le 1$, or $r = 2$ and $U$ is
anisotropic, the latter only if $W$ is even when $p = 2$.
\end{proposition}

\begin{proof}
Write $v = u + m$ with $u \in U$, $m \in M'$. Condition (a) says $u \not
\equiv 0 \bmod pU$, since $b(M', L) \subseteq p\ZZ_p$ and $U$ is
unimodular. Condition (b) is $b(v, v) \equiv 0 \bmod p$, respectively
$q(v) \equiv 0 \bmod 2$. For $p$ odd, $b(v, v) \equiv b(u, u) \bmod p$, which gives (1).
For $p = 2$, $q(v) \equiv \bar q(u) + \lambda(w) \bmod 2$, where $w$ is the
component of $v$ in $W$, since the cross terms vanish and $q$ is even on
$M''$. If $\lambda = 0$ this is $\bar q(u) = 0$; if $\lambda \ne 0$, for
each $u \ne 0$ exactly half of the choices of $w$ work. The count depends
only on the Jordan decomposition of $L \otimes \ZZ_p$, hence only on the
genus.
\end{proof}

For the genus $\{1\}^{-18}_{II}\{2\}^{1}_{7}\{9\}^{-1}\{5\}^{1}$ above,
$r = 18$ and $W$ is odd of rank $1$, so $n_2(G) = 2^{18} - 1 = 262\,143$
of the $2^{19} - 1$ points; this is the number the program finds for each
of its $28\,528$ classes. With $W$ even, $\bar q$ of minus type would give
$Z_2(U) = 2^{17} - 2^8 - 1$ instead.

\subsection{Symmetry of the relation}

\begin{lemma}\label{lem:symmetric}
For every prime $p$, if $N$ is the neighbour of an admissible line of $L$,
then $L$ is the neighbour of an admissible line of $N$.
\end{lemma}

\begin{proof}
Let $v$ be the corrected representative. Take $x \in L$ with $b(x, v)
\equiv 1 \bmod p$, which exists by (a), and
$w = p x \in L_v \subseteq N$. Then $b(w, v/p) = b(x, v)$ is prime to
$p$, so $b(w, N) \not\subseteq p\ZZ$, and $b(w, w) = p^2 b(x, x) \in
p^2\ZZ$, in $8\ZZ$ for $p = 2$ since $b(x, x)$ is even. So the line of $w$
is admissible for $N$, $w$ is already a corrected representative, and $N_w = L_v$ (both have index $p$ in $N$ and
$L_v \subseteq N_w$), and $N_w + \ZZ w/p = L_v + \ZZ x = L$.
\end{proof}

\subsection{Connectivity}
The \emph{neighbour graph} at $p$ has the classes of $G$ as vertices and
an edge from $L$ to $M$ for every point of $L$ whose neighbour is
isometric to $M$; by Lemma~\ref{lem:symmetric} its edges can be paired.
For $p \mid d$ no connectivity theorem is known, and the graph can be
empty: by Proposition~\ref{prop:npoints}, when $n_p(G) = 0$ no class has a
neighbour at $p$ at all. On the test data the graph at $p = 2$ was
connected whenever it was not empty (Section~\ref{sec:sweep}), but this
reflects the genera of the database rather than a general fact. When
the graph at a prime has neighbours but is not connected, its components
are unions of spinor genera, of equal mass but not of equal size
(Section~\ref{sec:components}). The enumeration does not rely on
connectivity: when the mass does not close at one prime, the next prime
is used.

\subsection{Recognition and expansion}
Every neighbour is brought to a canonical form, and a dictionary of the
canonical forms of the classes found decides in one lookup whether it is
new. For a new class the order of its automorphism group is computed and
$1/|\Aut|$ is added to the running mass. \emph{Expanding} a class $L$ at
$p$ means computing the orbits of $\Aut(L)$ on $\PP^{n-1}(\FF_p)$, keeping
one admissible representative of each orbit, and building and recognising
its neighbour. Two points of one orbit give isometric neighbours, so the
orbits only save work, and their sizes count the edges.

\section{The Hecke bookkeeping}\label{sec:hecke}

\subsection{The identity}
For classes $L$ and $M$ of $G$, let $T(L, M)$ be the number of points of
$\PP^{n-1}(\FF_p)$ for $L$ whose neighbour is isometric to $M$, the number
of edges from $L$ to $M$. The expansion of $L$ gives the row $T(L, \cdot)$
at no extra cost, from the sizes of the orbits.

\begin{proposition}\label{prop:hecke}
For every prime $p$ and all classes $L$, $M$ of the genus,
\[
\frac{T(L, M)}{|\Aut(L)|} = \frac{T(M, L)}{|\Aut(M)|}.
\]
\end{proposition}

\begin{proof}
Different points give different neighbours, so $T(L, M)$ is the number of
neighbours of $L$ isometric to $M$. Let $\Omega$ be the set of pairs
$(X, Y)$ of lattices on $V = L \otimes \QQ$ with $X \cong L$, $Y \cong
M$ and $Y$ a neighbour of $X$, and let $\OO(V)$ act on it. Fixing the
first lattice to be $L$, the orbits are those of $\Aut(L)$ on the
neighbours of $L$ isometric to $M$, and $\sum_{\text{orbits}}
1/|\text{stabiliser}| = T(L, M)/|\Aut(L)|$. By Lemma~\ref{lem:symmetric},
$Y$ is a neighbour of $X$ if and only if $X$ is one of $Y$, so fixing the
second lattice to be $M$ gives $T(M, L)/|\Aut(M)|$ for the same sum.
\end{proof}

For $p \nmid d$ this is the classical self-adjointness of the Hecke
operator for the inner product weighted by $1/|\Aut|$; the point is that
it holds at $p \mid d$ too.

\subsection{The deficit}
Let $E$ be the set of classes already expanded at $p$. By
Proposition~\ref{prop:hecke}, the edges from any class $L$ to the expanded
classes are known without expanding $L$, and
\[
\delta(L) = n_p(G) - |\Aut(L)| \sum_{M \in E} \frac{T(M, L)}{|\Aut(M)|}
\]
counts the points of $L$ whose neighbours are not yet accounted for. If
$\delta(L) = 0$, all neighbours of $L$ are expanded classes, hence known,
and the expansion of $L$ can be skipped. If the mass has not closed and
the graph at $p$ is connected, some missing class is a neighbour of a known
class of positive deficit. The skip
alone turns out to save little; the use of the deficit is to choose the
next class to expand.

\section{Scheduling the exploration}\label{sec:schedule}

\subsection{The problem}
The neighbour graph is not known in advance: its vertices are found as
the enumeration proceeds, and an edge is known only once it has been
probed, at the cost of one neighbour and one canonical form. The goal is
to find a set of edges that reaches every vertex, a spanning set of the
graph, while probing as few edges as possible, and to know when to stop,
which the mass tells. Two kinds of probe are available:
\begin{itemize}
\item a \emph{full expansion} of a class probes all its edges, one per
orbit of its automorphism group; it is exhaustive, but most of its edges
lead to known classes;
\item a \emph{random draw} probes one random edge of a class; it needs no
orbit computation, and early in the enumeration it very likely finds a new
class.
\end{itemize}
A schedule decides which probes to make, and in which order. Its quality
is measured by the number of canonical forms computed until the mass
closes.

\subsection{Three schedules}
\begin{description}
\item[out-prime] expand every class at one prime, the smallest prime not
dividing $d$. This is Kneser's setting, with its connectivity theorem, but
the projective spaces are huge.
\item[iterate] work with an increasing list of primes $2, 3, 5,
\dots$, described below.
\item[random walk] the random walk below, followed by the expansions of
the iterate schedule.
\end{description}

The iterate schedule is not a sequence of independent passes, one per
prime: the primes stay in play together, and the smaller ones always have
priority.

\begin{algorithm}[Iterate]
Keep the list $p_1 = 2 < p_2 < \dots < p_k$ of the primes brought in so
far, and for each $p_i$ the set of the classes already expanded at $p_i$.
Repeat, until the mass closes:
\begin{enumerate}
\item find the smallest $i$ such that some known class is not yet
expanded at $p_i$;
\item if there is one, choose such a class by the order of the
expansions (Section~\ref{sec:order}), with the deficits computed at $p_i$,
and expand it at $p_i$, recording its new classes;
\item if there is none, every known class is expanded at every prime in
play: bring in the next prime $p_{k+1}$.
\end{enumerate}
\end{algorithm}

Three consequences matter in practice.
\begin{itemize}
\item \emph{Back-expansion.} A class found at $3$ is unexpanded at $2$,
so it is expanded at $2$ before the expansions at $3$ resume. The cheap
prime keeps being exploited after a larger one has been brought in, and
every class is eventually expanded at every prime in play: the classes
found are the union of the components, for the graphs at $p_1, \dots,
p_k$ together, of the classes met.
\item \emph{When $2$ gives nothing.} If $n_2(G) = 0$, the expansions at
$2$ build no neighbour. They are cheap: the orbits are computed, and
since the deficit is $0$ from the start, the Hecke bookkeeping skips the
loop over the orbits right after. The schedule then reduces to working at $3$,
then $5$, and the genera of Section~\ref{sec:fail} are enumerated this
way.
\item \emph{Termination.} The run stops when the mass closes, that is when
the whole genus has been enumerated. A new prime is brought in only when
every known class has been expanded at every prime in play and the mass is
still open, and $p_{k+1}$ is the next prime, whether or not it divides
$d$. For $n \ge 3$ the primes not dividing $d$ have neighbours, and by
Kneser's theorem each of them connects every spinor genus to the spinor
genus given by the class of $p$ in the finite group of spinor genera. These
classes run over the whole group as $p$ varies, so the primes in play
eventually reach every spinor genus and the mass closes. The run also
stops, as an error, if the masses found exceed the mass of the genus, which
genuine neighbours cannot do.
\end{itemize}
The random-walk schedule uses the same list of primes and the same
priority for its full expansions; only the walk in front of it is new.

\subsection{The random walk}

\begin{algorithm}[Random walk]
Keep a list of pending classes, those not yet walked from, treated by
decreasing $|\Aut|$. For a pending class $L$:
\begin{enumerate}
\item let $b$ be the smallest integer with $|\Aut(L)| < 2^b$, and set the
hit bound to $\max(1, \lceil c_h b\rceil)$;
\item draw random points of $\PP^{n-1}(\FF_p)$ uniformly (at $p = 2$, a
random nonzero vector of $\FF_2^n$); a point that is not admissible counts
as a failed draw, and at most $c_f b$ failed draws are allowed;
\item recognise the neighbour; a new class is added to the pending list,
a known class counts as a hit;
\item stop when the hits reach the bound.
\end{enumerate}
When no class is pending, run the full expansions. Every class they find
is walked from at once, before the expansions resume.
\end{algorithm}

A walk never stops for finding too many new classes: only the hits and
the failed draws are bounded. The bound grows with $\log|\Aut(L)|$ since a
class with a large group has few orbits, and its random neighbours
concentrate on few classes. A small factor is best ($c_h = 0.25$, a single
hit for $|\Aut| \le 2^4$; Section~\ref{sec:resultswalk}): the walk is a
cheap harvest of the bulk of the classes, and stops as soon as it starts
meeting known ones. A walk that closes the mass on its own is possible
with a large factor, but costs more than the systematic expansion. The
full expansions remain necessary for the tail: the last classes, which are
reached through few edges.

\subsection{The order of the expansions}\label{sec:order}
Once the walk is exhausted, or from the start in the iterate schedule, the
classes are expanded one at a time, and the order decides how soon the
mass closes. Four rules choose the next class among the unexpanded ones:
\begin{description}
\item[creation] the order of discovery, the classic order.
\item[deficit] the largest deficit $\delta(L)$, ties to the larger
$|\Aut|$. It goes to the classes whose neighbourhood is least explored,
and if the mass has not closed, a missing class is adjacent to one of
them.
\item[aut] the largest $|\Aut(L)|$. Such classes have few orbits, so
their expansion is cheap, and lattices with large root systems tend to be
neighbours of each other: a missing class of large $|\Aut|$ is reached
through few edges from generic classes but through many from other
classes of large $|\Aut|$, by Proposition~\ref{prop:hecke}.
\item[mixed] one pick by deficit, then one by $|\Aut|$, in turn.
\end{description}
All four are exact: they only change which classes are expanded before the
mass closes. Each pure order has a blind spot. The deficit order sees the
whole graph through the edges already counted, and is very effective in
the bulk of the enumeration. But the classes it misses typically have high
symmetry, and such classes are adjacent, in practice, only to classes of
high symmetry: it makes sense to expand those in priority, which is what
the $|\Aut|$ order does. The $|\Aut|$ order, in turn, misses the classes of
ordinary $|\Aut|$ reached through few edges. The mixed order covers both tails; on
the genus of $28\,528$ classes above, the deficit order took $1103$
expansions, the $|\Aut|$ order missed four classes after $2$ hours, and
the mixed order needed $833$ expansions and a quarter of the canonical
forms of the deficit order (Section~\ref{sec:resultsorder}). It is our
default.

\subsection{The limits of scheduling}
No schedule removes the randomness of the tail. When one class $M$ is
missing, the missing mass is $1/|\Aut(M)|$, so $|\Aut(M)|$ is known, but
the edges leading to $M$ are not. A random neighbour lands on $M$ with
probability $(1/|\Aut(M)|)/m(G)$, which can be of order $10^{-4}$, and a
run whose path does not pass close to $M$ may spend many expansions on it.
The order of the orbit representatives decides which path a run follows,
and changing it only reshuffles which runs are unlucky. Single runs should
be compared with this variance in mind (Section~\ref{sec:resultsorder}).

\section{Canonical forms and automorphism groups}\label{sec:canonical}

Each neighbour needs a canonical form, and each new class its automorphism
group. One family of methods serves for the canonical form, the isometry
test and the automorphism group. All of them first reduce the Gram matrix
by LLL, $A \mapsto P A P^T$, work on the reduced matrix, and bring the
result back: $B \mapsto BP$ for a canonical basis, $g \mapsto P^{-1} g P$
for the generators of the group, $P_2^{-1} E P_1$ for an isometry. The
canonical form does not depend on the basis, but its cost does, and every
neighbour then gets exactly one reduction.

\subsection{Characteristic families and the graph method}
The canonical form of Dutour Sikiri\'c, Haensch, Voight and van Woerden
\cite{DHVW} set up the modern approach. A \emph{characteristic family} is
a finite set $V \subset L$ determined by the lattice alone, so that every
isometry maps the family of $L$ onto that of its image. Examples are the
vectors of norm at most the smallest $\lambda$ for which they span $L$, and
the \emph{iterated shortest vectors}: the shortest vectors of $L$ and, when
they are not of full rank, the same construction applied to the orthogonal
complement of their span in $L$. The latter family is of full rank and
stays small even when one direction of the lattice is much longer than the
others, but it spans only a sublattice of finite index; a variant completes
it, by closest vector computations, into a family spanning $L$. The configuration
$V$ is turned into a complete graph whose vertices are the vectors and
whose edges are coloured by the values $b(v, w)$. A canonical labelling of
this graph by nauty or traces orders $V$ canonically, and the Hermite
normal form of the ordered family gives a canonical basis of the lattice
it spans, hence a canonical Gram matrix of $L$ when $V$ spans $L$. The
automorphism group of the coloured graph gives $\Aut(L)$, and an isometry
test is a comparison of canonical forms. The cost grows with $|V|$, the
graph having $|V|^2$ edges; for the lattices met here, of rank up to $19$
with about $12\,000$ vectors of norm $4$, the family is large.

\subsection{The Plesken--Souvignier algorithm}
Plesken and Souvignier \cite{PleskenSouvignier} compute $\Aut(L)$ and test
isometry by a backtrack that never builds anything quadratic in the
family. Let $S$ be the set of vectors of norm at most $\max_i A_{ii}$, up
to sign. It is invariant under $\Aut(L)$, and contains the basis vectors
$e_1, \dots, e_n$, which is why the Gram matrix is reduced first: an LLL
reduced basis keeps the bound, hence $S$, small. An automorphism maps
$e_1, \dots, e_n$ to vectors $v_1, \dots, v_n$ of $S$ with
\[
b(v_i, v_j) = b(e_i, e_j) \quad \text{for all } i, j,
\]
and conversely such vectors define an automorphism, the matrix with rows
$v_i$, since the $e_i$ form a basis. The search chooses $v_1$, then $v_2$,
and so on, among the vectors of $S$ of the right norm and the right
products with the images already chosen. Three devices make it work.
\begin{itemize}
\item \emph{The fingerprint.} For each level $k$, the number $f_k$ of
vectors of $S$ with the products of $e_k$ against $e_1, \dots, e_{k-1}$
is an invariant: an automorphism maps those candidate sets bijectively.
The basis is first reordered so that the $f_k$ are as small as possible
early on, and a partial assignment is abandoned unless the number of
candidates at the next level is exactly $f_k$.
\item \emph{Vector sums.} At level $k$ every vector of $S$ carries the
tuple of its products with the last few chosen images. A partial
automorphism maps the classes of vectors with equal tuples onto each
other, with the same multiplicities, and maps the sum of each class to the
corresponding sum, so the Gram matrices of these sums must agree. Without
this refinement, lattices of rank $14$ to $16$ of moderate symmetry
already lead to a combinatorial explosion.
\item \emph{The stabiliser chain.} The group is assembled level by level
along the chain of pointwise stabilisers of $e_1, e_2, \dots$: once a
level is complete, the orbit of the image of $e_k$ under the group found
so far is known, and the candidates in one orbit need be searched only
once; Schreier generators found along the way complete the generating
set. The order is the product of the orbit lengths.
\end{itemize}
The isometry test is the same search with the images taken in the set
$S'$ of the second lattice. The algorithm gives no canonical form by
itself. One is obtained by \emph{orbit splitting}, once $\Aut(L)$ is
known as a permutation group on $S$: a prefix of vectors spanning
$\QQ^n$ is chosen one vector at a time, each time from the orbit of the
stabiliser of the earlier choices that minimises an isometry invariant
key (orthogonality to the prefix, orbit size, norms, products with the
prefix); ties are refined by the products with the whole family, and the
remaining ties are branched, keeping the lexicographically smallest
result. The prefix then pins every vector by its products, and the
reordered family gives the canonical basis as in the graph method. This
avoids the quadratic graph entirely, and works on families as large as
the $98\,280$ minimal pairs of the Leech lattice, but it requires the
automorphism group first.

\subsection{The root system}
The methods that win on the genera of this note use the root system. The
\emph{roots} of an even lattice are its vectors of norm $2$; they form a
root system $R$ of type ADE, whose reflections $s_r(x) = x - b(x, r) r$
are automorphisms of $L$. A positive system is chosen by a generic linear
form (the roots whose first nonzero coordinate is positive), and the
simple roots are the positive roots that are not a sum of two positive
roots; distinct simple roots have product $0$ or $-1$, which gives the
Dynkin diagram, its components and their types, and $|W(R)|$ from the
tables, with no group computation. The Weyl group $W(R)$, generated by the
simple reflections, is a normal subgroup of $\Aut(L)$, and acts simply
transitively on the chambers of $R$. With $\rho$ the Weyl vector of the
chosen chamber,
\[
\Aut(L) = W(R) \rtimes \Aut(L, \rho),
\]
where $\Aut(L, \rho)$, the \emph{residual group}, is the stabiliser of the
chamber; it acts on the Dynkin diagram and on the orthogonal complement
$R^\perp$ of the roots, which is root free. The lattice is an overlattice
of $\ZZ R \oplus R^\perp$, of index the \emph{glue index}. For the lattices
met here $W(R)$ is the bulk of $\Aut(L)$: the last class of the genus of
$28\,528$ classes, an overlattice of $A_{12} \oplus D_5 \oplus R^\perp$,
has $|\Aut| = 2|W(R)|$. Removing $W(R)$ from the configuration is what
makes the following methods fast.

\begin{description}
\item[Vinberg] The family is made of all the roots together with a
characteristic family of $R^\perp$, computed in $R^\perp$, which is root
free and of smaller rank, and lifted to $L$. It is invariant and of full
rank, but spans only $\ZZ R \oplus R^\perp$, so the canonical form orders
it by the graph method and then canonicalises the position of $L$ among
the overlattices of the sublattice it spans (the glue). The automorphism
group is computed as $W(R) \rtimes \Aut(L, \rho)$: the simple reflections
generate $W(R)$, of known order, and $\Aut(L, \rho)$ is the automorphism
group of the small family made of the simple roots and the characteristic
family of $R^\perp$, since an automorphism preserving the simple roots
preserves the chamber. An isometry test likewise reduces to the residual
families: an isometry composed with the element of the Weyl group that
brings the image chamber back is an isometry of the residual families.
\item[Weyl] The same, with only the simple roots, with both signs, in
place of all the roots \cite{BrandhorstHofmann}. The graph has $2 \cdot
\mathrm{rank}(R)$ root vertices instead of $|R|$, and its symmetries no
longer contain $W(R)$. The family depends on the chamber, but only up to
isometry: an isometry carries a chamber to a chamber, and the element of
$W(R)$ moving it back fixes $R^\perp$ pointwise. So the canonical form
does not depend on the chamber chosen.
\item[Weyl chamber] Let $V$ be a characteristic family spanning $L$. The
family is made of the simple roots and of the vectors of $V$ that lie in
the closed fundamental chamber and are not roots, with both signs
\cite{BrandhorstHofmann}. Since $V$ is invariant under $W(R)$ and the
chamber is a fundamental domain, this family still spans $L$ itself, so
the canonical basis is directly the Hermite normal form of the canonically
ordered family, with no glue step. The vectors of $V$ in the chamber are
computed without forming $V$: the family $V$ is built by a recursion of
closest vector problems in cosets $y + \ZZ R$, and the minimal vector of
such a coset in the chamber is unique, reached from $y$ by reflecting into
the chamber and subtracting a positive root $\delta$ whenever $b(y,
\delta) \ge 2$, which shortens $y$, after a rounding of the component of
$y$ in $\QQ R$ to start close. For the automorphism group and the isometry
test the simple roots are taken with one sign only: a symmetry of the
family then preserves the simple roots, hence the chamber, and the
symmetry group of the family is exactly $\Aut(L, \rho)$.
\end{description}

All the root-based methods fall back on the graph method for a root free
lattice. On the genera of this note the Weyl-chamber method is the
fastest for both the canonical form and the automorphism group, by a
factor $2$ over the next one and two orders of magnitude over
Plesken--Souvignier (Section~\ref{sec:resultscanon}). The recognition of
a neighbour by isometry tests against the known classes with the same
invariants, instead of a canonical form, is kept for checking.

\section{The orbits on $\PP^{n-1}(\FF_2)$}\label{sec:orbits}

An expansion starts with the orbits of $\Aut(L)$ on the $(p^n - 1)/(p -
1)$ points, with their sizes. The generic computation walks the points,
builds the vector of each, multiplies it by each generator ($n^2$
operations) and converts the image back to an index: at $p = 2$ and $n =
19$, about $4 \cdot 10^9$ operations per expansion. Once the canonical
form is fast, this dominates the full expansion at rank $19$.

At $p = 2$ a point is a nonzero vector of $\FF_2^n$, stored as an integer
$x \in [1, 2^n - 1]$ whose bits are its coordinates. A generator $g$ acts
$\FF_2$-linearly, so the image of $x$ is the XOR of the images of its set
bits. For each generator and each byte position $k$ we tabulate the $256$
images of the vectors supported on the bits $8k, \dots, 8k + 7$; the
image of $x$ is then the XOR of $\lceil n/8 \rceil$ table entries. The
orbits are found by a traversal with a visited bitmap, and their sizes,
which the Hecke bookkeeping needs, come for free. This makes the orbits a
negligible part of an expansion (Section~\ref{sec:resultsprofile}).

The generators can also be replaced by a few random products of them.
They generate a subgroup, whose orbits refine those of the group, so the
enumeration stays correct whatever happens; it only builds more
neighbours if the orbits are finer.

\section{Results}\label{sec:results}

\subsection{Test data}
The test data is the database DefLatDB of S.~Muller \cite{DefLatDB},
which lists for $8676$ genera of definite lattices of rank $3$ to $21$ a
complete set of representatives with the orders of their automorphism
groups. We use its $6333$ genera of even lattices of even determinant.
For each genus the seed is the first listed lattice, and the mass is the
sum of $1/|\Aut|$ over the listed classes. All runs are on one core,
with the rational arithmetic of FLINT \cite{FLINT}, which makes the
enumeration about $3.4$ times faster than with GMP rationals.

\subsection{The prime $2$ on DefLatDB}\label{sec:sweep}
We ran the iterate schedule with the creation order on the $6333$ genera,
with a cap of $60$~s and then $10$~min per genus. In this schedule every
class found is expanded at $p = 2$; only if the mass is still open when
all of them are expanded are the classes expanded at $3$, then at $5$, and
so on, each new class being expanded at all the primes used so far. The
table records the largest prime used when the mass closed. ``Needs $p =
3$'' thus means that the $2$-neighbours of the classes reachable from the
seed do not give the whole genus, and that the $3$-neighbours do; it says
nothing about whether $3$ divides $d$, and the prime $2$ always does.

\begin{table}[h]
\begin{tabular}{lr}
\toprule
largest prime used when the mass closes (of $4551$ genera counted) & genera \\
\midrule
$2$ & $4069$ \\
$3$ & $386$ \\
$5$ & $90$ \\
$7$ & $5$ \\
$11$ & $1$ \\
\bottomrule
\end{tabular}
\caption{The primes needed to close the mass, iterate schedule.}
\end{table}

\begin{observation}
When $p = 2$ fails, it fails completely: in every failing genus with
$h > 1$, no line of any class gives a $2$-neighbour at all, even when the
classes found at $3$ are expanded again at $2$. Every failing genus has
the anisotropic plane $\{1\}^{-2}_{II}$ as unimodular $2$-adic Jordan
component. When that component has rank at least $4$, or is the
hyperbolic plane, $p = 2$ always sufficed. Inside the anisotropic-plane
class $p = 2$ still works in about $40\%$ of the genera with $h > 1$.
\end{observation}

Proposition~\ref{prop:npoints} explains the observation. The failures are
the genera with $n_2(G) = 0$: $U$ is the anisotropic plane and the
$2$-modular component is even or absent. When $U$ is the anisotropic plane
and $p = 2$ works, the $2$-modular component must be odd, and its vectors
of odd $q$ compensate those of $U$. Conversely, in every genus counted
with $n_2(G) > 0$ the $2$-neighbour graph turned out to be connected on
the whole genus: the mass closed from a single seed.

Table~\ref{tab:treated} gives the number of classes expanded before the
mass closes, on the $3733$ genera with $h > 1$ closed at $p = 2$ alone.
The last class found is never expanded, since its arrival closes the
mass.

\begin{table}[h]
\begin{tabular}{lrrrrr}
\toprule
$h$ & genera & expanded, mean & expanded, max & fraction, mean & fraction, max \\
\midrule
$2$ & $377$ & $1.0$ & $1$ & $0.50$ & $0.50$ \\
$3$ & $332$ & $1.5$ & $2$ & $0.49$ & $0.67$ \\
$4$ & $275$ & $2.1$ & $3$ & $0.52$ & $0.75$ \\
$5$ & $225$ & $2.6$ & $4$ & $0.53$ & $0.80$ \\
$6$--$10$ & $761$ & $4.2$ & $9$ & $0.54$ & $0.90$ \\
$11$--$20$ & $742$ & $8.1$ & $18$ & $0.55$ & $0.95$ \\
$21$--$50$ & $672$ & $19.4$ & $46$ & $0.59$ & $0.97$ \\
$51$--$100$ & $343$ & $43.4$ & $90$ & $0.62$ & $0.96$ \\
$> 100$ & $6$ & $63.2$ & $84$ & $0.62$ & $0.82$ \\
\bottomrule
\end{tabular}
\caption{Classes expanded at $p = 2$ before the mass closes, creation order.}
\label{tab:treated}
\end{table}

Over all, the fraction is $0.55$ on average, with median $0.50$, minimum
$0.125$ and maximum $0.97$, and $94\%$ of the neighbours built are classes
already known.

\subsection{The genera where $p = 2$ fails}\label{sec:fail}
To see these genera completely, and not only those reached by the sweep
within its time caps, we listed them from their symbols. By
Proposition~\ref{prop:npoints}, $n_2(G) = 0$ exactly when the unimodular
$2$-adic component is the anisotropic plane and the $2$-modular component
is even or absent (a unimodular component of rank $0$ does not occur in
the database). Among the $6333$ genera, $598$ satisfy this, $493$ of them
with $h > 1$. For each of these we computed, from the complete DefLatDB
list of classes, the neighbour graphs at $3$, $5$, $7$, \dots, and the
number of connected components of the union of the graphs at the primes
$2, 3, \dots, q$, adding primes until the union is connected.

\begin{table}[h]
\begin{tabular}{lrrrr}
\toprule
primes needed & genera & $h$ max & $h$ median & rank \\
\midrule
$2, 3$ & $396$ & $191$ & $4$ & $3$--$12$ \\
$2, 3, 5$ & $91$ & $22$ & $3$ & $3$--$7$ \\
$2, 3, 5, 7$ & $5$ & $5$ & $3$ & $3$--$4$ \\
$2, 3, 5, 7, 11$ & $1$ & $2$ & $2$ & $3$ \\
\bottomrule
\end{tabular}
\caption{The $493$ genera with $n_2(G) = 0$ and $h > 1$, by the primes
needed to connect the neighbour graph.}
\label{tab:fail}
\end{table}

The result is all or nothing at every prime. Each prime either gives no
neighbour at all, $n_p(G) = 0$, and the number of components stays $h$,
or it connects the whole genus at once: in no genus does a prime join
only some of the classes. The primes that fail are exactly those where
the unimodular component of $L \otimes \ZZ_p$ has rank at most $1$ or is
an anisotropic plane, as Proposition~\ref{prop:npoints} says. In $161$ of
the $493$ genera the prime that connects is the smallest prime not
dividing $d$, the setting of Kneser's theorem; in the other $332$ it
divides $d$, but its unimodular component is large enough.

\emph{The genus that needs $11$.} It is the genus
$\{1\}^{-2}_{II}\{4\}^{1}_{1}\{3\}^{-2}\{5\}^{1}\{7\}^{-1}$, of rank $3$,
determinant $1260 = 2^2 \cdot 3^2 \cdot 5 \cdot 7$ and level $420$, with
$h = 2$ classes, both with $|\Aut| = 8$, so $m(G) = 1/4$, represented by
\[
\begin{pmatrix} 18 & 12 & 9 \\ 12 & 12 & 6 \\ 9 & 6 & 22 \end{pmatrix},
\qquad
\begin{pmatrix} 4 & 0 & 0 \\ 0 & 18 & 3 \\ 0 & 3 & 18 \end{pmatrix}.
\]
Every prime below $11$ divides $d$ and fails, for a local reason that can
be read off the symbol:
\begin{itemize}
\item at $2$ the unimodular component is the anisotropic plane, and there
is no $2$-modular component (the next scale is $4$);
\item at $3$ the component of scale $3$ has rank $2$, so the unimodular
component has rank $1$;
\item at $5$ and at $7$ the unimodular component has rank $2$, and it is
anisotropic.
\end{itemize}
So the number of components is $2$ for $\{2\}$, $\{2, 3\}$, $\{2, 3, 5\}$
and $\{2, 3, 5, 7\}$. At $11$, which does not divide $d$, every nonzero
isotropic line of the ternary form gives a neighbour, $n_{11}(G) = (11^2 -
1)/10 = 12$, and
\[
T_{11} = \begin{pmatrix} 8 & 4 \\ 4 & 8 \end{pmatrix}
\]
connects the two classes.

\emph{Why the failing genera are small.} The prime $p$ fails only if the
unimodular component of $L \otimes \ZZ_p$ has rank at most $2$, so that a
component of rank at least $n - 2$ has scale divisible by $p$, and
$p^{n-2}$ divides $d$; at $p = 2$, with no $2$-modular component, even
$4^{n-2}$ does. For $p = 2$ to fail in rank $n$ the determinant must
therefore be large, and this is what the database shows: the smallest
determinant of a failing genus is $48$ in rank $5$, $512$ in rank $9$ and
$1024$ in rank $11$ and $12$. A genus that needs a prime $q$ must fail at
every prime below $q$, so that $\prod_{p < q} p^{n - 2}$ divides $d$: this
pushes the genera that need $5$ or more into rank $3$ to $7$, and those
that need $7$ or $11$ into rank $3$ and $4$, where the class numbers are
small. For $n \ge 3$, the smallest prime not dividing $d$ always has
$n_p(G) > 0$, and by Kneser's theorem it connects each spinor genus; in
the database it always connected the whole genus, so no genus needed a
prime beyond it.
The failing genera also have smaller class numbers than the other genera
of the same rank (at most $191$ in rank $5$, against $1951$ for the
database in that rank, and $155$ against $15\,003$ in rank $6$); the
determinant condition does not explain this by itself, and we leave it as
an observation.

\subsection{Disconnected neighbour graphs}\label{sec:components}
In all the genera above, a prime that does not connect the genus gives no
neighbour at all, so that the components are the $h$ single classes, all
of size $1$ but of unequal masses (for c02371 at $p = 3$, $1/24$, $1/8$ and
$1/12$). To see a prime with neighbours and several components, we looked
at the genera with several spinor genera. Among the $4768$ even genera of
DefLatDB of rank at least $3$ with $2$ to $300$ classes, SageMath finds
$4761$ with one proper spinor genus and $7$ with two (and two improper
spinor genera as well); all seven have rank $3$ or $4$ and $2$ to $4$
classes. We computed their complete neighbour graphs at the eight primes
from $2$ to $19$ (Table~\ref{tab:components}).

\begin{table}[h]
\begin{tabular}{lrrrccccll}
\toprule
genus & $n$ & $d$ & $h$ & $p = 2$ & $p = 3$ & $p \equiv 2 \ (3)$ & $p \equiv 1 \ (3)$ & sizes & masses \\
\midrule
c02703 & 3 & 54 & 2 & 1 & $2^\circ$ & 1 & 2 & 1, 1 & $1/24$, $1/24$ \\
c02371 & 3 & 162 & 3 & 1 & $3^\circ$ & 1 & 2 & 2, 1 & $1/8$, $1/8$ \\
c02463 & 3 & 216 & 2 & $2^\circ$ & $2^\circ$ & 1 & 2 & 1, 1 & $1/24$, $1/24$ \\
c02465 & 3 & 216 & 2 & 1 & $2^\circ$ & 1 & 2 & 1, 1 & $1/8$, $1/8$ \\
c02617 & 3 & 378 & 4 & 1 & $4^\circ$ & 1 & 2 & 2, 2 & $1/6$, $1/6$ \\
c02677 & 3 & 486 & 3 & 1 & $3^\circ$ & 1 & 2 & 2, 1 & $1/8$, $1/8$ \\
c04148 & 4 & 729 & 3 & 1 & $3^\circ$ & 1 & 2 & 2, 1 & $1/48$, $1/48$ \\
\bottomrule
\end{tabular}
\caption{Number of connected components of the neighbour graph of the
seven genera with two spinor genera, at $p = 2$, $p = 3$, the primes $p =
5, 11, 17$ and the primes $p = 7, 13, 19$; $^\circ$ marks a prime with
$n_p(G) = 0$, whose components are single classes. The last two columns
give the sizes and the masses of the two components at $p \equiv 1 \bmod
3$, the same for $7$, $13$ and $19$.}
\label{tab:components}
\end{table}

The two situations are distinct.
\begin{itemize}
\item \emph{A prime with $n_p(G) = 0$} gives the $h$ single classes, of
unequal masses. This is the case of $3$ in all seven genera, and of $2$ in
c02463.
\item \emph{A prime with $n_p(G) > 0$} either connects the genus or gives
exactly two components, which are the two spinor genera. In these seven
genera the primes $5$, $11$, $17$, and $2$ when $n_2(G) > 0$, connect, and the primes $7$, $13$,
$19$, all $\equiv 1 \bmod 3$, give the two components; this includes $p = 7$
for c02617, where $7$ divides $d$ but $n_7(G) = 14$. The two components
always have the same mass, but not always the same number of classes:
in c02371, c02677 and c04148 they have $2$ and $1$ classes.
\end{itemize}

This agrees with the theory of spinor genera for $p \nmid d$: a
$p$-neighbour lies in the spinor genus obtained from that of $L$ by the
class of $p$ in the group of spinor genera, here of order $2$, so that the
components at $p$ are the cosets of the subgroup generated by that class,
and the class seems to be given here by the character $p \mapsto
(p/3)$, which we read off the data rather than derive. The equality of the
masses agrees with the classical fact that the spinor genera of a genus of
rank at least $3$ all have the same mass, which Hecke.jl uses to split the
mass of a genus among its spinor genera; the class numbers of the spinor
genera need not be equal, and here they are not. So when a neighbour graph
with neighbours is not connected, its components are unions of spinor
genera: equal in mass, not in size. That $p = 7$ behaves in the same way
in c02617, where it divides $d$, is an observation on one genus.

\subsection{The random walk}\label{sec:resultswalk}
For the tuning of the walk and of the orders we used $60$ genera with $h >
20$, drawn at random, $20$ in each of the ranges $h = 21$--$50$,
$51$--$100$ and $h > 100$, among the genera that the sweep of
Section~\ref{sec:sweep} closed within $40$~s. Counting the canonical forms
of neighbours (Table~\ref{tab:hits}), with the expansions after the walk
in decreasing $|\Aut|$:

\begin{table}[h]
\begin{tabular}{lrrr}
\toprule
setting & canonical forms & time & mass closed by the walk alone \\
\midrule
iterate & $101\,722$ & $755$~s & --- \\
walk, $c_h = 0$ & $64\,747$ & $561$~s & --- \\
walk, $c_h = 0.25$ & $65\,716$ & $513$~s & $0/60$ \\
walk, $c_h = 0.5$ & $80\,548$ & $662$~s & $0/60$ \\
walk, $c_h = 1$ & $104\,365$ & $971$~s & $4/60$ \\
walk, $c_h = 2$ & $148\,408$ & $1349$~s & $23/60$ \\
\bottomrule
\end{tabular}
\caption{The random walk at $p = 2$ against iterate, $60$ genera with $h >
20$. The last column was not recorded for $c_h = 0$; iterate has no walk.
With $c_h = 0$ the hit bound is always $1$.}
\label{tab:hits}
\end{table}

With $c_h = 0.25$ the walk saves $35\%$ of the canonical forms and $32\%$
of the time against iterate, and $41\%$ and $39\%$ on the genera with $h
> 100$. We take $c_f = 16$.

\subsection{The orders}\label{sec:resultsorder}
On the same $60$ genera (Table~\ref{tab:deficit60}), in the iterate
schedule, the deficit order saves $45\%$ of the canonical forms against
creation and is better on $52$ of the $60$ genera. After the walk the
deficit order is better on $38$ genera and worse on $22$, and costs $5\%$
more over all: on these mid-sized genera the walk already finds most
classes, and the order only rearranges a short tail.

\begin{table}[h]
\begin{tabular}{llrrrr}
\toprule
schedule & order & $h = 21$--$50$ & $51$--$100$ & $101$--$531$ & total \\
\midrule
iterate & creation & $5699$ & $19\,414$ & $76\,609$ & $101\,722$ \\
iterate & deficit & $4138$ & $10\,606$ & $41\,370$ & $56\,114$ \\
walk & aut & $5856$ & $14\,457$ & $45\,403$ & $65\,716$ \\
walk & deficit & $5164$ & $14\,760$ & $48\,410$ & $68\,334$ \\
\bottomrule
\end{tabular}
\caption{Canonical forms by order, $60$ genera with $h > 20$.}
\label{tab:deficit60}
\end{table}

Tables~\ref{tab:deficit} and~\ref{tab:orders216} were measured with the
code of earlier stages of this work, before the final versions of the
canonical form and of the orbit computation (Sections~\ref{sec:canonical}
and~\ref{sec:orbits}). They
compare orders and schedules run with the same code, and their times are
not comparable with those of Table~\ref{tab:final}. On larger genera of
determinant $30$ and $210$, with $10$ minutes each, the walk followed by
the deficit order is
clearly best (Table~\ref{tab:deficit}): it completes $4$ of the $6$ genera
and misses one class in each of the other two, while the walk with the
$|\Aut|$ order completes one, and iterate with the deficit order none.

\begin{table}[h]
\begin{tabular}{lrlll}
\toprule
genus & $h$ & walk + aut & iterate + deficit & walk + deficit \\
\midrule
c02188 (det 30) & $548$ & complete, $467$~s & $545$ & complete, $270$~s \\
c02189 (det 30) & $565$ & $564$ & $564$ & complete, $310$~s \\
c01440 (det 210) & $2692$ & $2681$ & $2687$ & $2691$ \\
c01439 (det 210) & $2700$ & $2693$ & $2698$ & complete, $513$~s \\
c01437 (det 210) & $2797$ & $2787$ & $2790$ & $2796$ \\
c01438 (det 210) & $2813$ & $2803$ & $2810$ & complete, $551$~s \\
\bottomrule
\end{tabular}
\caption{Classes found in $10$ minutes, $c_h = 0.25$.}
\label{tab:deficit}
\end{table}

The genus c02216, $\{1\}^{-18}_{II}\{2\}^{1}_{7}\{9\}^{-1}\{5\}^{1}$ with
$28\,528$ classes, shows why both deficit and $|\Aut|$ are needed. After
the same walk ($214\,654$ canonical forms):

\begin{table}[h]
\begin{tabular}{lrrl}
\toprule
order & full expansions & canonical forms in them & result \\
\midrule
deficit & $1103$ & $872\,732$ & complete \\
aut & $2716$ & $455\,353$ & $28\,524$ classes after $2$~h \\
mixed & $833$ & $223\,006$ & complete in $66$~min \\
\bottomrule
\end{tabular}
\caption{The orders on c02216.}
\label{tab:orders216}
\end{table}

The last class of the deficit run, $28\,528$, is an overlattice of
$A_{12} \oplus D_5 \oplus M$, with $M$ of rank $2$, determinant $4680$ and
minimum $36$, glue index $52$, and $|\Aut| = 2|W(A_{12})||W(D_5)| = 2.39
\cdot 10^{13}$, among the largest of the genus. It was found by the
expansion of class $24\,742$ ($A_4 A_8 D_4$, $|\Aut| = 1.67 \cdot
10^{10}$) through $9$ of its $262\,143$ points; conversely class $28\,528$
sends $12\,870$ points to $24\,742$, and $12\,870 \cdot 1.67\cdot 10^{10}
/ 2.39 \cdot 10^{13} = 9$, as Proposition~\ref{prop:hecke} says. By the
same identity, the classes reaching $28\,528$ most often are:

\begin{table}[h]
\begin{tabular}{lllr}
\toprule
class & roots & $|\Aut|$ & points leading to $28\,528$ \\
\midrule
$28\,528$ & $A_{12} D_5$ & $2.4 \cdot 10^{13}$ & $6862$ \\
$26\,193$ & $A_{16}$ & $7.1 \cdot 10^{14}$ & $6188$ \\
$27\,330$ & $A_9 D_7$ & $2.3 \cdot 10^{12}$ & $700$ \\
$26\,199$ & $A_7 A_9$ & $2.9 \cdot 10^{11}$ & $252$ \\
$27\,480$ & $A_1 A_4 A_6 E_6$ & $1.3 \cdot 10^{11}$ & $180$ \\
$26\,195$ & $A_8 D_8$ & $3.7 \cdot 10^{12}$ & $112$ \\
$24\,742$ & $A_4 A_8 D_4$ & $1.7 \cdot 10^{10}$ & $9$ \\
\bottomrule
\end{tabular}
\end{table}

The $A_{16}$ class sends $2.4\%$ of its points to the last class and has
few orbits, but the deficit order never took it. The $|\Aut|$ order missed
four classes of ordinary groups, of rank $5225$ to $14\,993$ of $28\,528$
by $|\Aut|$. The last class of the mixed run, of $|\Aut| = 663\,552$, one
of those the $|\Aut|$ order missed, came from a deficit pick. We did not
run the creation order on this genus.

The Hecke identity was also checked numerically on $300$ other genera,
$60$ where $p = 2$ fails and $240$ where it suffices, drawn at random among
those the sweep closed within $60$~s,
expanding every class, with $5666$ expansions at $p = 2, 3, 5, 7$, many
at a prime dividing the determinant. The skip of the classes of deficit
$0$ saved $161$ canonical forms on the $60$ genera, $0.2\%$ with iterate
and $0.01\%$ with the walk.

\emph{Variance.} On c01437 ($2797$ classes), with the walk and the mixed
order, $10$ seeds of the walk give $195$ to $235$ full expansions ($25$ to
$28$~s) in nine runs, and $409$ ($45$~s) in one. In that run the
second-to-last class came after $217$ expansions, as in the others, and
the $192$ remaining expansions were all spent on the last class, an
ordinary one ($|\Aut| = 5.8 \cdot 10^6$, missing mass $1/5\,806\,080$). A
random $2$-neighbour lands on it with probability about $9 \cdot 10^{-5}$,
so about $12\,000$ draws, the order of the $16\,000$ neighbours of those
$192$ expansions.

\subsection{The neighbour graph}\label{sec:graph}
To see what the orders are up against, we computed the whole neighbour
graph at $p = 2$ of ten genera of the test data, of rank $15$ to $19$ and
with $548$ to $2813$ classes, by expanding every class of the DefLatDB
list: the matrix $T(L, M)$ in full. This is the only exhaustive
computation of the note; it took $3$ to $11$ minutes per genus, while the
genera with tens of thousands of classes would need weeks.

The random neighbour walk has the transition matrix $P = T / n_2(G)$. By
Proposition~\ref{prop:hecke} it is reversible, with stationary
distribution
\[
\pi(L) = \frac{1/|\Aut(L)|}{m(G)},
\]
so $D^{1/2} P D^{-1/2}$, with $D = \mathrm{diag}(\pi)$, is symmetric with
the spectrum of $P$, and $1 = \lambda_1 > \lambda_2 \ge \dots \ge
\lambda_h$. The spectral gap $1 - \lambda_2$ measures the expansion: the
conductance $\Phi$ of the graph, the least proportion of the stationary
flow leaving a set of stationary mass at most $1/2$, satisfies $(1 -
\lambda_2)/2 \le \Phi \le \sqrt{2(1 - \lambda_2)}$ (Cheeger), and the walk
mixes in at most $\log(4/\pi_{\min})/(1 - \lambda_2)$ steps.
Table~\ref{tab:graph} gives these measures, together with the number of
expansions needed to find every class from the seed, in the order of
discovery and for a greedy oracle that knows the graph and always expands
the found class reaching the most classes not yet found.

\begin{table}[h]
\begin{tabular}{lrrrrrrrrr}
\toprule
genus & $n$ & $h$ & $\lambda_2$ & $\lambda_h$ & diam. & degree & $\pi(\text{max}\,|\Aut|)$ & creation & oracle \\
\midrule
c02188 & 19 & 548 & $0.502$ & $-0.004$ & 4 & 96 & $2.8\cdot 10^{-15}$ & 511 & 22 \\
c02189 & 19 & 565 & $0.502$ & $-0.011$ & 4 & 95 & $1.5\cdot 10^{-16}$ & 558 & 23 \\
c02089 & 17 & 972 & $0.505$ & $-0.010$ & 5 & 103 & $4.2\cdot 10^{-14}$ & 792 & 36 \\
c02088 & 17 & 1\,475 & $0.505$ & $-0.012$ & 4 & 135 & $3.2\cdot 10^{-13}$ & 1\,387 & 47 \\
c02091 & 17 & 2\,311 & $0.505$ & $-0.002$ & 5 & 175 & $4.6\cdot 10^{-16}$ & 2\,293 & 61 \\
c02090 & 17 & 2\,351 & $0.505$ & $-0.012$ & 5 & 168 & $2.1\cdot 10^{-14}$ & 2\,280 & 65 \\
c01440 & 15 & 2\,692 & $0.511$ & $-0.015$ & 5 & 137 & $3.3\cdot 10^{-13}$ & 2\,602 & 84 \\
c01439 & 15 & 2\,700 & $0.510$ & $-0.015$ & 6 & 133 & $3.3\cdot 10^{-14}$ & 2\,697 & 83 \\
c01437 & 15 & 2\,797 & $0.510$ & $-0.013$ & 5 & 130 & $4.7\cdot 10^{-13}$ & 2\,597 & 86 \\
c01438 & 15 & 2\,813 & $0.511$ & $-0.013$ & 5 & 132 & $4.7\cdot 10^{-13}$ & 2\,441 & 88 \\
\bottomrule
\end{tabular}
\caption{The neighbour graphs at $p = 2$: second and last eigenvalue of
the walk, diameter, median number of distinct neighbour classes,
stationary probability of the class of largest $|\Aut|$, and expansions to
find every class from the seed.}
\label{tab:graph}
\end{table}

Four facts stand out.
\begin{itemize}
\item \emph{The graphs are excellent expanders.} The Hecke identity holds
exactly on every pair of classes, every graph is connected, of diameter
$4$ to $6$, and the spectral gap is $0.49$ to $0.50$ in every case. The spectrum
is layered: besides $\lambda_1 = 1$ there are a few eigenvalues near
$1/2$, then groups near $1/4$, $1/8$, $1/16$, and a bulk near $0$, with
$|\lambda_h| \le 0.015$. Such large Hecke eigenvalues are those of
non-tempered automorphic representations, as for the Niemeier lattices
\cite{ChenevierLannes}; we do not pursue their interpretation here.
\item \emph{The stationary distribution is extremely uneven.} The class of
largest $|\Aut|$ has stationary probability $10^{-16}$ to $10^{-13}$,
against $1/h \approx 10^{-3}$. A walk, however well it mixes, lands on it
in proportion to $1/|\Aut|$: this is why the random walk alone never
closes the mass, and why the order by $|\Aut|$ is needed in the tail.
Good expansion and rare classes are not in conflict; the rare classes
are rare by their weight, not by their position in the graph.
\item \emph{Few expansions suffice in principle.} An oracle finds every
class after expanding $22$ to $88$ classes, $3$ to $4\%$ of the genus,
while the order of discovery expands $80$ to $99\%$ of it. With the walk
and the mixed order the program needs $29$ to $409$ full expansions on the
same genera (Table~\ref{tab:final}), after a walk that has found most of
the classes. The gap to the oracle is what an order could still gain.
\item \emph{The degrees are large.} A class has a median of $95$ to $175$
distinct neighbour classes, and the class of largest degree up to
$544$, so that a few well-chosen expansions cover the genus: the
difficulty is to choose them without knowing the graph.
\end{itemize}

\subsection{Canonical forms and automorphism groups}\label{sec:resultscanon}
On the first $150$ classes of c02189 (determinant $30$, rank $19$) and of
c01437 (determinant $210$, rank $15$), the mean time per class:

\begin{table}[h]
\begin{tabular}{lrr}
\toprule
canonical form & c02189 & \\
\midrule
Weyl chamber & $46$~ms & \\
Weyl & $94$~ms & \\
Vinberg & $249$~ms & \\
Plesken--Souvignier & $4.8$~s (max $43$~s) & \\
\midrule
automorphism group & c02189 & c01437 \\
\midrule
Weyl chamber & $38$~ms (max $56$) & $16$~ms (max $23$) \\
Vinberg & $73$~ms & $35$~ms \\
iterated shortest & $229$~ms & $110$~ms \\
Plesken--Souvignier & $1.5$~s (max $12$~s) & $79$~ms \\
graph & $> 9$~s & $1.0$~s (max $74$~s) \\
\bottomrule
\end{tabular}
\caption{Methods for the canonical form and the automorphism group.}
\end{table}

All methods that completed gave the automorphism group orders of
DefLatDB. The Weyl-chamber method has no heavy tail.

\subsection{Profile and orbits}\label{sec:resultsprofile}
Before the bitmask orbits, a profile of c02216 put $82\%$ of the time of
a full expansion at rank $19$ in the orbit computation and $16\%$ in the
canonical forms; at rank $16$ (c01914), $30\%$ and $66\%$. The bitmask
computation brought the orbits of an expansion at rank $19$ from about
$1.5$~s to $14$~ms. The canonical forms of the $\approx 3000$ neighbours
of that expansion take about $120$~s, so the orbits are now negligible.
In the walk at rank $19$, $90\%$ of the time is in the canonical forms:
the Weyl-chamber family $47\%$, the canonical labelling $24\%$, the LLL
reduction $16\%$, the root system $10\%$; the automorphism groups of the
new classes take $7\%$, and the construction of the neighbours $4\%$.

The automorphism groups have $10$ to $20$ generators on these genera, all
distinct and nontrivial modulo $2$. Two to four random products of $20$
generators usually give the same orbits and make the orbit computation
about $3$ times faster, but this saves under $1\%$ of a run, so the
option is off by default.

\subsection{Final runtimes}
With the walk ($c_h = 0.25$), the mixed order, the Weyl-chamber method,
the bitmask orbits and FLINT, on $31$ genera of DefLatDB of rank $14$ to
$19$ (Table~\ref{tab:final}). The time is the wall-clock time to the last
class, which closes the mass; the CPU time equals it. All $31$ genera
close the mass at $p = 2$ alone, and every $|\Aut|$ found is one of
DefLatDB.

\begin{longtable}{lrrrrr}
\toprule
genus & $n$ & $\det$ & $h$ & time (min) & full expansions \\
\midrule
\endhead
c02188 & 19 & 30 & 548 & 0.2 & 29 \\
c02189 & 19 & 30 & 565 & 0.2 & 61 \\
c02089 & 17 & 90 & 972 & 0.2 & 49 \\
c02088 & 17 & 90 & 1\,475 & 0.3 & 93 \\
c02091 & 17 & 90 & 2\,311 & 0.5 & 131 \\
c02090 & 17 & 90 & 2\,351 & 0.5 & 130 \\
c01440 & 15 & 210 & 2\,692 & 0.5 & 226 \\
c01439 & 15 & 210 & 2\,700 & 0.5 & 231 \\
c01437 & 15 & 210 & 2\,797 & 0.8 & 409 \\
c01438 & 15 & 210 & 2\,813 & 0.5 & 237 \\
c02215 & 19 & 90 & 16\,700 & 7.8 & 567 \\
c02216 & 19 & 90 & 28\,528 & 13.9 & 821 \\
c02217 & 19 & 90 & 28\,959 & 15.9 & 985 \\
c01664 & 15 & 302 & 31\,190 & 6.3 & 1867 \\
c01824 & 16 & 256 & 31\,640 & 9.1 & 1683 \\
c01822 & 16 & 256 & 31\,722 & 7.1 & 1337 \\
c01821 & 16 & 256 & 32\,058 & 7.4 & 1389 \\
c01823 & 16 & 256 & 32\,068 & 7.2 & 1343 \\
c01814 & 16 & 248 & 32\,191 & 7.2 & 1505 \\
c01813 & 16 & 248 & 32\,260 & 6.5 & 1353 \\
c01098 & 14 & 2048 & 33\,566 & 14.0 & 2183 \\
c01866 & 16 & 260 & 33\,819 & 7.6 & 1473 \\
c01867 & 16 & 260 & 33\,940 & 6.8 & 1297 \\
c02213 & 19 & 82 & 36\,267 & 13.2 & 913 \\
c01915 & 16 & 300 & 36\,568 & 8.3 & 1525 \\
c01916 & 16 & 300 & 36\,575 & 10.1 & 1749 \\
c01913 & 16 & 300 & 36\,896 & 9.7 & 1743 \\
c01914 & 16 & 300 & 36\,904 & 9.5 & 1684 \\
c01097 & 14 & 2048 & 39\,036 & 12.0 & 1977 \\
c01876 & 16 & 272 & 40\,617 & 10.4 & 1821 \\
c01877 & 16 & 272 & 40\,617 & 10.1 & 1817 \\
\midrule
total & & & & 204.3 & \\
\bottomrule
\caption{Time to the last class, and number of full expansions at $p = 2$.}
\label{tab:final}
\end{longtable}

The genera of rank $19$ need fewer expansions per class, but each
expansion builds about $3000$ neighbours. The genera c01437 and c01098
show the variance of the tail: their number of full expansions is about
twice that of comparable genera.

\subsection{What did not work}
\begin{description}
\item[Large primes in the walk.] Walking at primes in $[3, 20]$ or
$[50, 200]$ instead of $2$, on the $60$ genera with $h > 20$: $60\,378$
and $62\,982$ canonical forms against $65\,716$, and $4$ to $11\%$ more
time. The walk finds fewer new classes per neighbour as $p$ grows ($18\%$
at $2$, then $16\%$ and $14\%$), each neighbour costs a little more, and
the hit rule stops the walk earlier. It stays as an option, since classes
of high symmetry can be far apart at $2$ and close at a large prime (the
Niemeier lattice $D_{24}^+$ reaches the Leech lattice at $p = 47$).
\item[Deduplication by invariants.] Keeping one lattice per value of a
cheap invariant, with the mass as certificate, fails on both counts. On
c02189 and c01437, the root system, the root decomposition and an
isometry invariant together cost $48$ and $19$~ms, against $66$ and
$28$~ms for the canonical form at the time, and they still merge $13\%$
and $39\%$ of the classes ($9\%$ and $33\%$ with $|\Aut|$ added). The
theta series up to norm $4$ or $6$ costs $15$ to $300$ times a canonical
form.
\item[Skipping by the deficit alone.] $0.2\%$ of the canonical forms.
\item[Fewer generators.] Under $1\%$.
\item[A better fixed order of the representatives.] It only reshuffles
which runs are unlucky.
\end{description}

\section{Comparison with other programs}\label{sec:comparison}

\subsection{The programs}
Magma \cite{Magma} has a genus enumeration for definite lattices; its
code is not available, and we do not discuss it further. Assaf, Chen, Garg and Wang \cite{AssafChenGargWang}
enumerate the lattices of given rank and determinant, listing the genus
symbols in SageMath and computing the classes of each genus with Magma,
by neighbours and by a descent from a genus of rank one higher in the
manner of Chenevier and Ta\"ibi \cite{ChenevierTaibi}. The isometry and
automorphism programs of Plesken and Souvignier \cite{PleskenSouvignier},
available for instance in PARI/GP, are the usual building blocks. The two
open source enumerations of definite genera that we know of are the
following; the descriptions are taken from their source code.

\begin{itemize}
\item \emph{Hecke.jl} \cite{Hecke}, part of the OSCAR computer algebra
system, provides \texttt{enumerate\_\allowbreak definite\_\allowbreak genus} for definite
integral lattices of rank at least $3$. It first computes one
representative of each spinor genus, and enumerates each spinor genus
separately, at the smallest \emph{Kneser prime}: a prime at which the
genus is isotropic, which is not improperly automorphous, and at which $L
\otimes \ZZ_p$ is maximal integral. At a prime dividing $d$, maximality
holds exactly when $p$ divides the level only once and the component of
scale $p$ has rank $1$, or rank $2$ with $p$ odd and the sign that makes
it anisotropic; in particular it excludes $p = 2$ as soon as $4$ divides
the level. The
neighbours come from the orbits of the automorphism group on the lines
when there are fewer than $10^6$ of them, and from random lines otherwise.
A neighbour is recognised by isometry invariants (minimum, root system,
kissing number, $|\Aut|$) and then by isometry tests against the known
classes with the same invariants. Each spinor genus stops when its share
of the mass, the mass divided by the number of spinor genera, is reached.
\item \emph{SageMath} \cite{Sage} computes the classes of a genus with
\texttt{Genus.representatives}. For a definite genus it takes one seed per
spinor genus and iterates the neighbours at the smallest prime not
dividing $d$, from the orbits on the lines when $p^n \le 2^{18}$ and from
random lines otherwise, until the mass is reached; a neighbour is compared
by an equivalence test with every class found. For definite genera of rank
above $6$ it calls Magma by default.
\end{itemize}

The program of this note differs from both in three ways: it works on the
whole genus from one seed, at the primes $2, 3, 5, \dots$ in turn whether
or not they divide the determinant, and with every admissible line,
whether or not $L \otimes \ZZ_p$ is maximal; it recognises the neighbours
by a canonical form, one dictionary lookup each, instead of isometry
tests; and it schedules the exploration by a random walk and the Hecke
bookkeeping.

\subsection{Benchmark}
We ran the three programs on the same genera of DefLatDB, from the same
seed, the first listed lattice: our program with the random walk and the
default settings, Hecke.jl 0.40.1 (\texttt{enumerate\_\allowbreak
definite\_\allowbreak genus} with its defaults) and SageMath 10.9
(\texttt{Genus.representatives} with its own backend). Each run had a cap
of $30$~minutes and $10$~GB; a program that hit the cap or failed was not
run on the larger genera of the same group. Every run that finished found
the class number of DefLatDB. The times of Hecke.jl and SageMath are those
of the enumeration call, without the loading of Julia or Sage (about
$50$~s for Julia), while ours is the whole process, so that times below
$2$~s are dominated by the start of the program.

\begin{table}[h]
\begin{tabular}{lrrrrrr}
\toprule
genus & $n$ & $d$ & $h$ & ours & Hecke.jl ($p$) & SageMath \\
\midrule
c06165 & 6 & 2880 & 45 & 1 s & 1.2 s (3) & 171 s \\
c00178 & 10 & 3840 & 46 & 1 s & 19 s (3) & 956 s \\
c01129 & 14 & 256 & 51 & 1 s & 290 s (3) & $> 1800$ s \\
c00208 & 10 & 432 & 101 & 1 s & 304 s (5) & --- \\
c01002 & 14 & 128 & 107 & 1 s & 772 s (3) & --- \\
c00591 & 12 & 576 & 210 & 2 s & 566 s (3) & --- \\
c01018 & 14 & 144 & 288 & 3 s & $> 1800$ s (5) & --- \\
\bottomrule
\end{tabular}
\caption{Genera of even determinant. In brackets the prime used by
Hecke.jl, its smallest Kneser prime; --- not run, the program having timed
out on a smaller genus.}
\label{tab:cmp_even}
\end{table}

\begin{table}[h]
\begin{tabular}{lrrrrrr}
\toprule
genus & $n$ & $d$ & $h$ & ours & Hecke.jl & SageMath \\
\midrule
c04293 & 4 & 945 & 25 & 1 s & 1.0 s & 2.2 s \\
c07753 & 8 & 2025 & 20 & 1 s & 1.6 s & 2.6 s \\
c00623 & 12 & 81 & 24 & 2 s & 1.9 s & 213 s \\
c01130 & 14 & 27 & 25 & 1 s & 1.9 s & failed \\
c02112 & 18 & 11 & 33 & 1 s & 20 s & --- \\
c02123 & 18 & 15 & 51 & 2 s & 69 s & --- \\
c02127 & 18 & 19 & 111 & 3 s & 202 s & --- \\
c02133 & 18 & 23 & 177 & 4 s & 121 s & --- \\
c01942 & 16 & 49 & 271 & 4 s & 111 s & --- \\
\bottomrule
\end{tabular}
\caption{Genera of odd determinant, where all three programs work at $p =
2$. SageMath failed on c01130 by an overflow of the default PARI stack
($1$~GB) in the computation of an automorphism group.}
\label{tab:cmp_odd}
\end{table}

The two groups separate the effects. When $2$ divides $d$
(Table~\ref{tab:cmp_even}), Hecke.jl never uses $p = 2$: for all these
genera $L \otimes \ZZ_2$ is not maximal integral, so $2$ is not a Kneser
prime (Hecke.jl's own test, \texttt{is\_maximal\_integral\_bilinear},
confirms it on each of them). It works at its smallest Kneser prime, $3$
or $5$; in rank $14$ the $2.4 \cdot 10^6$ lines at $3$, and the $1.5 \cdot
10^9$ lines at $5$ for c01018, exceed its threshold of $10^6$, so that it
draws random lines. SageMath works at the smallest prime not dividing $d$,
here $7$, $7$ and $3$ on the three genera it ran. The factor between our
program and Hecke.jl is from about $20$ to several hundred from rank $10$
on, and Hecke.jl timed out at $288$
classes.

When $d$ is odd (Table~\ref{tab:cmp_odd}), the three programs work at the
same prime, and from the orbits on the lines, $2^n \le 2^{18}$. On the
small genera, up to about $25$ classes, the three are comparable, apart
from SageMath from rank $12$ on. On the genera of rank $16$ and $18$ with
$33$ to $271$ classes the factor between our program and Hecke.jl is $20$
to $70$. This part of the gap does not come from the prime: it comes from
the recognition, one canonical form and a dictionary lookup against
invariants followed by isometry tests in Hecke.jl and by equivalence tests
against every known class in SageMath, from the scheduling, and from the
implementation (the orbits at $p = 2$ on bitmasks, Section~\ref{sec:orbits}).
The benchmark does not separate these three contributions. The use of
$p = 2$ when it divides $d$ thus adds to an advantage that exists without
it, and it is what makes the genera of rank $15$ to $19$ and even
determinant reachable at all.

\section{Open questions}

The order in which the graph is explored changes what is obtained, and
how fast: the same genus is closed after $833$ or $1103$ expansions, or not
at all in two hours, depending on the order alone, and two runs of the
same schedule differing only in the seed of the walk can differ by a
factor $2$. This raises several questions.

\begin{question}
How far are the orders from the best possible? An oracle that knows the
graph needs far fewer expansions (Section~\ref{sec:graph}). Is there an
online rule, using only the classes found, their automorphism groups and
the Hecke rows already computed, with a guaranteed ratio to that optimum?
\end{question}

\begin{question}
The mixed order alternates deficit and $|\Aut|$ picks in a fixed
proportion. Should the proportion adapt during the run, for instance by
rewarding the rule whose last picks found new classes, as a bandit
problem?
\end{question}

\begin{question}
Within one expansion, the orbits are taken in a fixed order, and the
expansion stops when the mass closes. Would taking the orbits by
increasing size, or by a predicted chance of novelty, shorten the last
expansions? Similarly, when should the random walk stop and the
expansions start, and is it worth restarting the walk from the classes
of large deficit at the end?
\end{question}

\begin{question}
The tail of an enumeration consists of a few classes reached through very
few points. The missing mass gives $|\Aut|$ of the missing class when one
class is missing, and the Hecke identity makes classes of large $|\Aut|$
likelier to reach it, but $T(M, L)$ is unknown for the missing $M$. Is
there a better guide than the deficit and $|\Aut|$ to choose the classes
to expand at the end?
\end{question}

\section*{Acknowledgments}

I thank Simon Brandhorst and John Voight for useful conversations.

\section*{Tool and computational resource disclosure}

Following the Leiden Declaration on Artificial Intelligence and
Mathematics \cite{Leiden}, we describe the automated tools used.

\emph{Large language model.} Claude Code, with the model Claude Opus 5.5
of Anthropic, was used throughout this work, under the direction of the
author: to implement and test the changes to \texttt{polyhedral\_common}
described here (the random walk, the Hecke bookkeeping, the orders of
expansion, the dispatch of the lattice methods, the bitmask orbits), to
run the benchmarks and the computations of Section~\ref{sec:results} and
analyse their output, and to draft this manuscript, including its tables
and the first versions of the proofs of Lemma~\ref{lem:lift},
Proposition~\ref{prop:npoints}, Lemma~\ref{lem:symmetric} and
Proposition~\ref{prop:hecke}. The author takes responsibility for the
content.

\emph{Mathematical software.} \texttt{polyhedral\_common}
\cite{polyhedral_common} for all the lattice computations, with FLINT
\cite{FLINT} and GMP for the arithmetic and nauty and traces for the
canonical labellings; Julia with its standard linear algebra for the
spectra of Section~\ref{sec:graph}; Hecke.jl and SageMath for the
comparison of Section~\ref{sec:comparison}; Python for the preparation and
the analysis of the data. No proof assistant was used.

\emph{Data and computational resources.} The test data is DefLatDB
\cite{DefLatDB}. All computations ran on a single desktop computer, one
process at a time on one core, with a memory cap of $10$~GB; the longest
single run, the complete neighbour graph of a genus of $2351$ classes in
rank $17$, took about $11$ minutes, and the benchmark of Table~\ref{tab:final} $204$
minutes.

\end{document}